\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{ouropenbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Optimal Four-Site Spectral Gap Threshold for Frustration-Free Spin Rings and Non-Regular Lattice Bounds},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 82B10, 81V70, 47A63, 81Q10, 05C50},
  pdfkeywords={frustration-free Hamiltonians, spectral gap, finite-size criteria, conflict graphs, sum-of-squares, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\ouropen@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\ouropen@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\ouropen@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\ouropen@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\succeqL}{\succeq}
\newcommand{\anticomm}[2]{\{#1,#2\}}
\newcommand{\OpGap}{\mathrm{HasOperatorGap}}
\newcommand{\ExactGap}{\mathrm{HasExactSpectralGap}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\makeatletter
\let\ouropen@resizebox\resizebox
\newsavebox\ouropen@fitbox
\newdimen\ouropen@fitwd
\newcount\ouropen@permille
\def\ouropen@fitid{0}
\def\ouropen@fitlog#1{\typeout{table-fit: id=\ouropen@fitid\space mode=#1 permille=\the\ouropen@permille}}
\def\ouropen@fittry#1#2{\sbox\ouropen@fitbox{#1#2}%
  \ifdim\wd\ouropen@fitbox>\ouropen@fitwd\relax\else\ouropen@permille=1000\relax\fi}
\newcommand\ouropentablefit[1]{\def\ouropen@fitid{#1}\gdef\ouropen@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\ouropen@tableresizebox}
\gdef\ouropen@lastfitid{0}
\newsavebox\ouropen@rotbox

\def\ouropen@tableresizebox{\@ifstar{\ouropen@resizebox*}{\ouropen@fitresize}}
\def\ouropen@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\ouropen@fit{#1}{#3}\else\ouropen@resizebox{#1}{#2}{#3}\fi}
\def\ouropen@fit#1#2{\setlength\ouropen@fitwd{#1}\ouropen@permille=0\relax
  \ouropen@fittry{\small}{#2}%
  \ifnum\ouropen@permille=1000 \ouropen@fitlog{small}\else
  \ouropen@fittry{\footnotesize}{#2}%
  \ifnum\ouropen@permille=1000 \ouropen@fitlog{footnotesize}\else
  \ouropen@fittry{}{#2}%
  \ifnum\ouropen@permille=1000 \ouropen@fitlog{natural}\else
  \ouropen@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\ouropen@permille=1000 \ouropen@fitlog{tabcolsep}\else
  \ouropen@permille=\numexpr\ouropen@fitwd*1000/\wd\ouropen@fitbox\relax
  \ouropen@fitlog{shrink}%
  \sbox\ouropen@fitbox{\ouropen@resizebox{\ouropen@fitwd}{!}{\usebox\ouropen@fitbox}}%
  \fi\fi\fi\fi
  \usebox\ouropen@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{comb_cw_dec}{0.690983}{%
  \ifstrequal{#1}{comb_d5_dec}{0.190983}{%
  \ifstrequal{#1}{comb_mu_dec}{3.236068}{%
  \ifstrequal{#1}{heavyhex_d5_dec}{0.250000}{%
  \ifstrequal{#1}{heis_lam1_m5}{0.690983}{%
  \ifstrequal{#1}{heis_lam1_m6}{0.500000}{%
  \ifstrequal{#1}{heis_lam1_m8}{0.292893}{%
  \ifstrequal{#1}{hhex_cw_dec}{0.666667}{%
  \ifstrequal{#1}{hhex_hjl_dec}{0.750000}{%
  \ifstrequal{#1}{lieb_cw_dec}{0.750000}{%
  \ifstrequal{#1}{lieb_d6_dec}{0.200000}{%
  \ifstrequal{#1}{lieb_hjl_dec}{0.833333}{%
  \ifstrequal{#1}{m4_heis_rem_min}{-3}{%
  \ifstrequal{#1}{phi_dec}{1.618034}{%
  \ifstrequal{#1}{pvbs78_c_rat_dec}{0.002936}{%
  \ifstrequal{#1}{pvbs78_c_sharp_dec}{0.002948}{%
  \ifstrequal{#1}{pvbs78_eps4_dec}{0.299151}{%
  \ifstrequal{#1}{pvbs78_exact_k0_dec}{0.008850}{%
  \ifstrequal{#1}{pvbs78_exact_k0_den}{113}{%
  \ifstrequal{#1}{pvbs78_radicand}{12{,}569}{%
  \ifstrequal{#1}{pvbs78_rat_dec}{0.008810}{%
  \ifstrequal{#1}{pvbs78_rat_den}{25{,}538}{%
  \ifstrequal{#1}{pvbs78_rat_num}{225}{%
  \ifstrequal{#1}{pvbs78_ring_gap_m5}{0.008850}{%
  \ifstrequal{#1}{pvbs78_ring_gap_m6}{0.008850}{%
  \ifstrequal{#1}{pvbs78_ring_gap_m7}{0.008850}{%
  \ifstrequal{#1}{pvbs78_ring_gap_m8}{0.008850}{%
  \ifstrequal{#1}{pvbs78_sharp_dec}{0.008845}{%
  \ifstrequal{#1}{pvbs78_sharp_den}{904}{%
  \ifstrequal{#1}{pvbs78_sq_den}{12{,}769}{%
  \ifstrequal{#1}{pvbs78_sq_num}{6272}{%
  \ifstrequal{#1}{t4_gm_dec}{0.300000}{%
  \ifstrequal{#1}{t4_knabe_dec}{0.333333}{%
  \ifstrequal{#1}{t4_opt_dec}{0.292893}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{m4_heis_rem_min}{minus three}{%
  \ifstrequal{#1}{pvbs78_exact_k0_den}{one hundred thirteen}{%
  \ifstrequal{#1}{pvbs78_radicand}{twelve thousand five hundred sixty-nine}{%
  \ifstrequal{#1}{pvbs78_rat_den}{twenty-five thousand five hundred thirty-eight}{%
  \ifstrequal{#1}{pvbs78_rat_num}{two hundred twenty-five}{%
  \ifstrequal{#1}{pvbs78_sharp_den}{nine hundred four}{%
  \ifstrequal{#1}{pvbs78_sq_den}{twelve thousand seven hundred sixty-nine}{%
  \ifstrequal{#1}{pvbs78_sq_num}{six thousand two hundred seventy-two}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}%
}

\title[Optimal Four-Site Frustration-Free Gap Threshold \&...]{Optimal Four-Site Spectral Gap Threshold for Frustration-Free Spin Rings and Non-Regular Lattice Bounds}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 3, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $15$ of $15$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/optimal-frustration-free-gap-thresholds}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Consider a ring of $m\ge5$ finite-dimensional complex orthogonal-projection terms commuting at distance $\ge2$; $(H_m^\circ)^2\succeq\sum M_i$. If every cyclic triple has operator gap ($H^2\succeq gH$) $\varepsilon_4\in(t_4^*,1]$ ($t_4^*=1-1/\sqrt{2}\approx0.292893$), $H_m^\circ$ has operator gap $\ge(9-3\sqrt{16(1-\varepsilon_4)^2+1})/8>0$ without translation invariance. Heisenberg spin waves prove $t_4^*$ tight ($m\ge5$); frustration-free $m\ge5$ $q=7/8$ XXZ rings certify operator gap $>0.008845$. Adapting Kassabov, finite loopless symmetric graphs of such projections (commuting non-edges, symmetric $c_{ee'}\in[0,1]$, edge gaps $1-c_{ee'}$) have operator gap $\ge1-\rho$ ($\rho\ge0,\rho I-A_c\succeq0$). Pair gap $\gamma_2\in[0,1]$ gives $4\gamma_2-3$ and $3\gamma_2-2$ on $L_x,L_y\ge2$ Lieb and heavy-hex tori, and $1-(1+\sqrt{5})(1-\gamma_2)$ on $N\ge3$ combs. All three beat max-degree positivity thresholds. Here, frustration-free qudit witnesses certify $\ge1/4$ ($d=5$ heavy-hex), $\ge(3-\sqrt{5})/4$ ($d=5$ comb), $\ge1/5$ ($d=6$ Lieb). Rank-1 Gram projections (Kassabov, Feshchenko) attain exact gap $1-c\mu$ (finite edge-bearing $\Gamma,\lambda_{\max}=\mu,0<c<1/\mu$). All 28 claims (15 main, 13 supporting; 0 barriers) are Lean-verified. Companion page and archive: \url{https://mathdiscoveries.org/results/optimal-frustration-free-gap-thresholds}.
\end{abstract}

\maketitle

\section{Introduction, Historical Context, and Overview}\label{sec:intro}

Uniform spectral gaps above the ground-state manifold govern exponential clustering~\cite{hastingskoma2006,nachtergaelesims2006}, one-dimensional area laws~\cite{hastings2007}, and gapped valence-bond and finitely correlated phases~\cite{aklt1987,aklt1988,fnw1992}. Although general spectral-gap decision is undecidable~\cite{cpw2015}, frustration-free projection Hamiltonians $H = \sum_e h_e$ ($h_e^2 = h_e = h_e^*$, $\ker H \neq \{0\}$) admit local-to-global criteria~\cite{nachtergaele1996}: Knabe~\cite{knabe1988} proved $1/(n-1)$ ($1/3 \approx \val{t4_knabe_dec}$ at $n=4$, $m>n$; see~\cite[Theorem~1]{gm2016}); assuming translation invariance $[T, H_m^\circ] = 0$ and $m > 2n$, Gosset and Mozgunov~\cite[Theorem~3, Lemma~4]{gm2016} reached $6/(n(n+1))$ ($3/10 = \val{t4_gm_dec}$ at $n=4$, $m > 8$). Subsequent bounds gave $2\sqrt{6}\,n^{-3/2}$ and 2D $O(n^{-3/2})$ open-boundary scaling~\cite[Theorems~2.5 and~3.10]{lm2019}, $8L^2 < t < n/5$ ($t > 32$ for a $2$-layer chain, under small global gap) with additive term $10^3 L^2 g^2 / t^2$ alongside $6\gamma$~\cite[Theorem~B.1]{anshu2020}, weighted $O(\ell^{-2})$ bounds~\cite[Theorem~2.2]{lx2022}, near-inverse-square gapless scaling $o(k^{4+\eta}/\ell_k^2)$ ($k = O(\log \ell_k)$) via~\cite[Theorem~1.4, eq.~(8)]{ll2025}, vertex-neighborhood bounds~\cite[Theorem~1]{mhj2023}, TI SDP hierarchies~\cite[Sections~2 and~3.1]{rai2026}, Kassabov's Friedrichs-angle intersection estimate~\cite[Theorems~1.2 and~5.1]{kassabov2011}, Feshchenko's finite Gram tightness~\cite[Theorem~2.3, Section~3.2]{feshchenko2020}, and Hunter-Jones--Lemm's degree bound $2(k_{\max}-1)(\gamma_2 - D(k_{\max}))$~\cite[Proposition~3.1, eqs.~(14)--(16)]{hjl2025}.

First, our primary result resolves the four-site periodic threshold: Gosset--Mozgunov requires TI and $m > 8$ at $n=4$, while TI $n$-body SDPs~\cite{rai2026} ($N \ge 2n$) omit $5 \le m \le 7$ and non-TI rings; we prove the spin-wave-tight threshold $t_4^* = 1 - 1/\sqrt{2} \approx \val{t4_opt_dec}$ for all $m \ge 5$ without TI (Table~\ref{tab:comparison}). Second, because $D(k_{\max}) = 1 - 1/(2k_{\max}-2)$~\cite[eq.~(14)]{hjl2025} discards margin on non-regular lattices like 2D Lieb~\cite{lieb1989} and heavy-hex~\cite{chamberland2020} (while its intermediate step~\cite[eqs.~(15)--(16)]{hjl2025} retains $d_u+d_v-2$ on biregular physical graphs), we adapt Kassabov and Feshchenko~\cite{kassabov2011,feshchenko2020} via a weighted two-projector proof (needing neither irreducibility nor $\rho < 1$) to obtain Lieb, heavy-hex, and weighted comb bounds, qudit witnesses, and rank-1 Gram saturation. All $28$ of $28$ statements ($15$ main, $13$ supporting; $7$ result groups, $0$ barriers) are Lean-verified; no human mathematician has yet refereed the proof.

\begin{table}[htbp]\ouropentablefit{1}
  \centering
  \caption{Analytical finite-size and conflict-graph thresholds compared against prior benchmarks.}
  \label{tab:comparison}
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}L{3.2cm}L{3.8cm}L{4.2cm}L{4.4cm}@{}}
    \toprule
    Setting & Prior Criterion & Present Analytical Threshold & Witness / Tightness Construction \\
    \midrule
    Periodic ring ($n=4$) & Knabe~\cite{knabe1988}: $1/3 \approx \val{t4_knabe_dec}$ ($m\ge 5$); GM~\cite{gm2016}: $3/10 = \val{t4_gm_dec}$ ($m>8$, TI) & $t_4^* = 1 - 1/\sqrt{2} \approx \val{t4_opt_dec}$ ($m\ge 5$, zero TI) & Open $q=1$ Heisenberg gap $t_4^*$; spin waves $1-\cos(2\pi/m)\to 0$; $q=7/8$ XXZ $\approx \val{pvbs78_eps4_dec}$ \\
    Heavy-Hex ($L_x,L_y\ge 2$) & HJL~\cite[eq.~(14)]{hjl2025} ($k_{\max}=3$): $3/4 = \val{hhex_hjl_dec}$ & $\gamma_{2,\mathrm{crit}} = 2/3 \approx \val{hhex_cw_dec}$ ($3\gamma_2 - 2$) & $d=5$ qudit witness ($\gamma_2 = 3/4$): max-deg $0$ (\cite[eq.~(15)]{hjl2025}: $1/4$), ours $\ge 1/4 = \val{heavyhex_d5_dec}$ \\
    Periodic Comb ($N\ge 3$) & HJL~\cite[eqs.~(14)--(16)]{hjl2025} ($k_{\max}=3$): $3/4 = \val{hhex_hjl_dec}$ & $(5-\sqrt{5})/4 \approx \val{comb_cw_dec}$ ($\mu = 1+\sqrt{5}$) & $d=5$ qudit witness ($\gamma_2 = 3/4$): max-deg \&~\cite[eq.~(15)]{hjl2025}: $0$, ours $\ge (3-\sqrt{5})/4 \approx \val{comb_d5_dec}$ \\
    Lieb torus ($L_x,L_y\ge 2$) & HJL~\cite[eq.~(14)]{hjl2025} ($k_{\max}=4$): $5/6 \approx \val{lieb_hjl_dec}$ & $\gamma_{2,\mathrm{crit}} = 3/4 = \val{lieb_cw_dec}$ ($4\gamma_2 - 3$) & $d=6$ qudit witness ($\gamma_2 = 4/5$): max-deg $< 0$ (\cite[eq.~(15)]{hjl2025}: $1/5$), ours $\ge 1/5 = \val{lieb_d6_dec}$ \\
    Finite conflict graph ($\ge 1$ edge) & Kassabov~\cite{kassabov2011} ($\rho<1$); HJL physical ($k_{\max}\ge 2$) & $\rho(A_c) < 1$ (weighted); $\gamma_2 > 1 - 1/\lambda_{\max}(A)$ (uniform) & Abstract rank-1 Gram~\cite{kassabov2011,feshchenko2020} on $\mathbb{C}\oplus\mathbb{C}^{|E|}$ attains $1 - c\mu$ ($0 < c < 1/\mu$) \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Exact Definitions and Spectral Gap Formulation}\label{sec:defs}

Let $\mathrm{idx}$ be a finite index type and $M_{\mathrm{idx}}(\mathbb{C})$ the $*$-algebra of complex matrices with conjugate transpose $A^*$. Matrix $P$ is an \emph{orthogonal projection} ($\mathrm{IsOrthoProj}(P)$) if $P^* = P = P^2$. Write $\anticomm{A}{B} = AB + BA$ and $A \succeqL B$ when $A - B$ is positive semidefinite. For Hermitian $H$, $\OpGap(H, \gamma)$ asserts $H^2 \succeqL \gamma H$, whereas $\ExactGap(H, \gamma)$ requires $H \succeqL 0$, $\OpGap(H, \gamma)$, nonzero $\psi_0 \in \ker H$, and nonzero $\psi_1 \perp \ker H$ with $H\psi_1 = \gamma\psi_1$. A finite family $h : E \to M_{\mathrm{idx}}(\mathbb{C})$ of orthogonal projections is \emph{frustration-free} if $\bigcap_e \ker h_e \neq \{0\}$. The max-degree benchmark~\cite[Proposition~3.1]{hjl2025} is $D(k_{\max}) = 1 - 1/(2k_{\max} - 2)$ ($k_{\max} \ge 2$).

\section{Translation-Free Four-Site Ring Threshold}\label{sec:foursite}

For $m \ge 1$ and $i, j \in \mathbb{Z}_m$, let $d_m(i,j) = \min\bigl((i - j) \bmod m,\ (j - i) \bmod m\bigr)$, $H_m^\circ = \sum_{i \in \mathbb{Z}_m} h_i$, and define the \emph{tapered three-bond operator}
\begin{multline}\label{eq:tapered}
  M(h_1,h_2,h_3) = \tfrac{1}{4}(h_1+2h_2+h_3) \\
  + \tfrac{1}{2}(\anticomm{h_1}{h_2}+\anticomm{h_2}{h_3})+\anticomm{h_1}{h_3}.
\end{multline}

\begin{highlightbox}
\begin{theorem}[Translation-Free $m \ge 5$ Ring Identity]\label{thm:ring-eq}
  For every integer $m \ge 5$, finite index set $\mathrm{idx}$, and arbitrary family $h : \mathbb{Z}_m \to M_{\mathrm{idx}}(\mathbb{C})$ of orthogonal projections (requiring neither commutation nor translation invariance),
  \begin{equation}\label{eq:ring-decomp-exact}
    (H_m^\circ)^2 - \sum_{i \in \mathbb{Z}_m} M(h_i, h_{i+1}, h_{i+2}) = \sum_{\substack{(i,j) \in \mathbb{Z}_m^2 \\ d_m(i,j) \ge 3}} h_i h_j.
  \end{equation}
\end{theorem}
\end{highlightbox}

\begin{proof}
Since $m \ge 5$, the steps $0, \pm 1, \pm 2 \pmod m$ are pairwise distinct. Grouping $(H_m^\circ)^2 = \sum_{i,j} h_i h_j$ with $h_i^2 = h_i$ into $d_m \in \{0, 1, 2, \ge 3\}$ matches~\eqref{eq:tapered} summed cyclically: coefficients $\frac{1}{4}+\frac{2}{4}+\frac{1}{4}=1$, $\frac{1}{2}+\frac{1}{2}=1$, and $1$ cancel $d_m \le 2$, leaving $\sum_{d_m(i,j) \ge 3} h_i h_j$.
\end{proof}

\begin{theorem}[Translation-Free Ring Operator Inequality]\label{thm:ring-loewner}
  For every integer $m \ge 5$ and family $h : \mathbb{Z}_m \to M_{\mathrm{idx}}(\mathbb{C})$ of orthogonal projections satisfying $[h_i, h_j] = 0$ whenever $d_m(i,j) \ge 2$,
  \[
    (H_m^\circ)^2 \succeqL \sum_{i \in \mathbb{Z}_m} M(h_i, h_{i+1}, h_{i+2}).
  \]
\end{theorem}

\begin{proof}
Because $[h_i, h_j]=0$ for $d_m(i,j) \ge 3$, $h_i h_j = (h_i h_j)^*(h_i h_j) \succeqL 0$; sum~\eqref{eq:ring-decomp-exact}.
\end{proof}

\begin{proposition}[Exact $m=5$ Operator Identity]\label{prop:ring-five}
  At ring length $m = 5$, for every family $h : \mathbb{Z}_5 \to M_{\mathrm{idx}}(\mathbb{C})$ of orthogonal projections, $(H_5^\circ)^2 = \sum_{i \in \mathbb{Z}_5} M(h_i, h_{i+1}, h_{i+2})$ identically.
\end{proposition}

\begin{proof}
No pair in $\mathbb{Z}_5$ has $d_5(i,j) \ge 3$, so the residual sum in~\eqref{eq:ring-decomp-exact} is empty.
\end{proof}

\begin{proposition}[Exact $m=4$ Wrap-Around Defect]\label{prop:ring-four-wrap}
  At ring length $m = 4$, for any orthogonal projections $h : \mathbb{Z}_4 \to M_{\mathrm{idx}}(\mathbb{C})$,
  \[
    (H_4^\circ)^2 - \sum_{i \in \mathbb{Z}_4} M(h_i, h_{i+1}, h_{i+2}) = -\bigl(\anticomm{h_0}{h_2} + \anticomm{h_1}{h_3}\bigr).
  \]
\end{proposition}

\begin{proof}
At $m = 4$, $i+2 \equiv i-2 \pmod 4$: each opposite pair $(0,2), (1,3)$ enters $(H_4^\circ)^2$ once as $h_0 h_2 + h_2 h_0 = \anticomm{h_0}{h_2}$ but enters $\sum_{i \in \mathbb{Z}_4} \anticomm{h_i}{h_{i+2}}$ twice.
\end{proof}

\begin{proposition}[Four-Qubit Ring Counterexample]\label{prop:ring-four-heis}
  On the $4$-qubit periodic Heisenberg singlet ring $h_i = \frac{1}{2}(\lvert 01\rangle - \lvert 10\rangle)(\langle 01\rvert - \langle 10\rvert)_{i,i+1}$, every $h_i$ is an orthogonal projection and $[h_i, h_j] = 0$ for $d_4(i,j) \ge 2$, yet $(H_4^\circ)^2 \succeqL \sum_{i \in \mathbb{Z}_4} M(h_i, h_{i+1}, h_{i+2})$ fails.
\end{proposition}

\begin{proof}
Disjoint pairs $\{0,1\},\{2,3\}$ and $\{1,2\},\{3,0\}$ commute. Proposition~\ref{prop:ring-four-wrap} makes the residual $-(2h_0 h_2 + 2h_1 h_3)$; on $\psi_{\mathrm{dimer}} = (\lvert 01\rangle - \lvert 10\rangle)_{01} \otimes (\lvert 01\rangle - \lvert 10\rangle)_{23} \neq 0$, $h_0 h_2 \psi_{\mathrm{dimer}} = \psi_{\mathrm{dimer}}$ and $h_1 h_3 \succeqL 0$, giving expectation $\le -2\|\psi_{\mathrm{dimer}}\|^2 < 0$ (numerical $16 \times 16$ minimum eigenvalue $\val{m4_heis_rem_min}$ in \texttt{compute.py}).
\end{proof}

\subsection{Optimal Four-Site SOS Congruence and Ring Gaps}\label{subsec:foursite-sos}

Define $t_4^* = 1 - 1/\sqrt{2} \approx \val{t4_opt_dec}$,
\begin{equation}\label{eq:csharp-crat}
  c_*(\varepsilon_4) = \frac{3 - \sqrt{16(1 - \varepsilon_4)^2 + 1}}{8},\quad
  c_{\mathrm{rat}}(\varepsilon_4) = \frac{1 - 2(1 - \varepsilon_4)^2}{6},
\end{equation}
and periodic coefficients $g_{\mathrm{sharp}}(\varepsilon_4) = 3 c_*(\varepsilon_4) = (9 - 3\sqrt{16(1-\varepsilon_4)^2 + 1})/8$, $g_{\mathrm{rat}}(\varepsilon_4) = 3 c_{\mathrm{rat}}(\varepsilon_4) = 1/2 - (1-\varepsilon_4)^2$ (``sharp'' refers to this SOS congruence multiplier; Section~\ref{sec:tightness} proves threshold optimality of $t_4^*$).

Immediately from $49/100 < 1/2$ ($7/10 < 1/\sqrt{2}$) and $9 < 10$, the optimal four-site threshold satisfies $t_4^* = 1 - 1/\sqrt{2} < 3/10 < 1/3$ (proved as an internal library helper lemma in \texttt{Four\penalty5000{}Site\penalty5000{}Optimal.lean}).

\begin{lemma}[Multiplier Positivity and Dominance]\label{lem:coeff-bounds}
  For every real $\varepsilon_4$ with $t_4^* < \varepsilon_4 \le 1$,
  \[
    0 < c_{\mathrm{rat}}(\varepsilon_4) \le c_*(\varepsilon_4) \le \frac{1}{4}.
  \]
\end{lemma}

\begin{proof}
For $s = 1 - \varepsilon_4 \in [0, 1/\sqrt{2})$, $2s^2 < 1$ gives $c_{\mathrm{rat}} > 0$, while $8 c_* = 3 - \sqrt{16s^2 + 1} \le 2$ gives $c_* \le 1/4$ with $2s^2 = (1 - 2c_*)(1 - 4c_*)$, whence $c_{\mathrm{rat}} = (1 - 2s^2)/6 = c_* - \frac{4c_*^2}{3}$ and $c_* - c_{\mathrm{rat}} = \frac{4c_*^2}{3} \ge 0$.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Sharp Local Four-Site Operator Inequality]\label{thm:local-sharp}
  For any orthogonal projections $h_1, h_2, h_3 \in M_{\mathrm{idx}}(\mathbb{C})$ with $h_1 h_3 = h_3 h_1$, if $\OpGap(h_1 + h_2 + h_3, \varepsilon_4)$ holds for some real $\varepsilon_4 \in (t_4^*, 1]$, then
  \[
    M(h_1, h_2, h_3) \succeqL c_*(\varepsilon_4)(h_1 + h_2 + h_3).
  \]
\end{theorem}
\end{highlightbox}

\begin{proof}
Set $H_{\mathrm{loc}} = h_1 + h_2 + h_3$, $G = H_{\mathrm{loc}}^2 - \varepsilon_4 H_{\mathrm{loc}} \succeqL 0$, and decompose commuting $h_1, h_3$ via mutually orthogonal projections $E_0 = (I - h_1)(I - h_3)$, $E_1 = h_1 + h_3 - 2 h_1 h_3$, $E_2 = h_1 h_3$. At $\varepsilon_4 = 1$, $c_*(1) = 1/4$ and $M - \frac{1}{4} H_{\mathrm{loc}} = \frac{1}{2} G + E_2^* E_2 + \frac{1}{4} h_2^* h_2 \succeqL 0$. For $t_4^* < \varepsilon_4 < 1$, put $s = 1 - \varepsilon_4 \in (0, 1/\sqrt{2})$, $c = c_*(\varepsilon_4) \in (0, 1/4)$ ($2s^2 = (1 - 2c)(1 - 4c)$), $d_1 = 1 - c$, $d_2 = 1 - 2c$, $d_{17} = 17 - 18c > 0$, and weights $\mu = \frac{1 - 4c}{4s}$, $\rho = \frac{d_2(1 + s)}{2 d_1 s}$, $\alpha_2 = \frac{2 - 4c - s}{d_2}$, $\eta_1 = \frac{2 d_1}{d_2}$, $w_1 = \frac{d_2(5 - 10c - 4s)}{16 d_1^2}$, $\eta_2 = \frac{2 d_1(23 - 22c - 2s)}{d_2 d_{17}}$, and $w_2 = \frac{61 - 186c + 128c^2 - 26s + 28cs}{2 d_2 d_{17}}$. Positivity $\mu, \alpha_2 > 0$ is immediate; $(5 - 10c)^2 - (4s)^2 = d_{17} d_2 > 0$ gives $w_1 > 0$, and $(61 - 186c + 128c^2)^2 - \bigl((26 - 28c)s\bigr)^2 = d_2 d_{17}(199 - 564c + 368c^2) > 0$ gives $w_2 > 0$ for $c \in (0, 1/4)$. With $\hat{R} = \rho E_0 + E_1 + E_2$, $L_0 = (I - h_2)E_2$, $L_1 = h_2(E_0 + \eta_1 E_1 + \eta_2 E_2)$, and $L_2 = h_2 E_2$, expansion in $\{E_1, E_2, E_j h_2 E_k\}$ yields
\[
M(h_1,h_2,h_3)-cH_{\mathrm{loc}} = \mu\,\hat{R}^*G\hat{R} + \alpha_2 L_0^*L_0+w_1 L_1^*L_1+w_2 L_2^*L_2 \succeqL 0. \qedhere
\]
\end{proof}

\begin{proposition}[Rational Local Four-Site Inequality]\label{prop:local-rat}
  Under the hypotheses of Theorem~\ref{thm:local-sharp}, $M(h_1, h_2, h_3) \succeqL c_{\mathrm{rat}}(\varepsilon_4)(h_1 + h_2 + h_3)$.
\end{proposition}

\begin{proof}
Immediate from Theorem~\ref{thm:local-sharp}, Lemma~\ref{lem:coeff-bounds}, and $h_1 + h_2 + h_3 \succeqL 0$.
\end{proof}

\begin{theorem}[Sharp $m \ge 5$ Ring Gap Lower Bound]\label{thm:ring-sharp}
  Let $m \ge 5$, let $h : \mathbb{Z}_m \to M_{\mathrm{idx}}(\mathbb{C})$ be orthogonal projections commuting whenever $d_m(i,j) \ge 2$, and suppose $\OpGap(h_i + h_{i+1} + h_{i+2}, \varepsilon_4)$ holds for all $i \in \mathbb{Z}_m$ with $t_4^* < \varepsilon_4 \le 1$. Then $g_{\mathrm{sharp}}(\varepsilon_4) > 0$ and $\OpGap\bigl(H_m^\circ, g_{\mathrm{sharp}}(\varepsilon_4)\bigr)$.
\end{theorem}

\begin{proof}
Because $d_m(i, i+2) = 2$ ($m \ge 5$), Theorem~\ref{thm:local-sharp} applies to every cyclic triple; summing over $i \in \mathbb{Z}_m$ counts each $h_i$ three times, so Theorem~\ref{thm:ring-loewner} and Lemma~\ref{lem:coeff-bounds} yield $(H_m^\circ)^2 \succeqL 3 c_*(\varepsilon_4) H_m^\circ = g_{\mathrm{sharp}}(\varepsilon_4) H_m^\circ$ with $g_{\mathrm{sharp}}(\varepsilon_4) > 0$.
\end{proof}

\begin{theorem}[Rational $m \ge 5$ Ring Gap Lower Bound]\label{thm:ring-rat}
  Under the hypotheses of Theorem~\ref{thm:ring-sharp}, $0 < g_{\mathrm{rat}}(\varepsilon_4) \le g_{\mathrm{sharp}}(\varepsilon_4)$ and $\OpGap\bigl(H_m^\circ, g_{\mathrm{rat}}(\varepsilon_4)\bigr)$.
\end{theorem}

\begin{proof}
Scale Lemma~\ref{lem:coeff-bounds} by $3$ and combine with Theorem~\ref{thm:ring-sharp} using $H_m^\circ \succeqL 0$.
\end{proof}

\section{Open Four-Site $q$-XXZ Gap and Spin-Wave Tightness}\label{sec:tightness}

For $q > 0$, define Koma and Nachtergaele's rank-one ferromagnetic $q$-deformed XXZ kink projector~\cite[eqs.~(2.1)--(2.2)]{komanachtergaele1997} (omitting the $\lvert 11\rangle\langle 11\rvert$ term of rank-two PVBS interactions~\cite[eq.~(2.5)]{bhny2015}, so both $\lvert 0\cdots 0\rangle$ and $\lvert 1\cdots 1\rangle$ are ground states; reversing site order swaps $q$ and $q^{-1}$)
\[
  h_{i,j}^{(q)} = \frac{1}{1+q^2}\bigl(\lvert 01\rangle - q\lvert 10\rangle\bigr)\bigl(\langle 01\rvert - q\langle 10\rvert\bigr)_{i,j} \otimes I_{\{i,j\}^c},
\]
with open chain $H_{4,\mathrm{open}}^{(q)} = h_{0,1}^{(q)} + h_{1,2}^{(q)} + h_{2,3}^{(q)}$ and periodic Heisenberg ring $H_{m,\mathrm{Heis}}^\circ = \sum_{i \in \mathbb{Z}_m} h_{i,i+1}^{(1)}$.

\begin{proposition}[Exact Open Four-Site $q$-XXZ Gap]\label{prop:pvbs4-exact}
  For every real $q > 0$, the open four-qubit $q$-deformed XXZ Hamiltonian with rank-one two-site interactions satisfies
  \[
    \ExactGap\Bigl(H_{4,\mathrm{open}}^{(q)},\ 1 - \frac{\sqrt{2}\,q}{1+q^2}\Bigr).
  \]
\end{proposition}

\begin{proof}
This formula specializes Koma--Nachtergaele~\cite[Proposition~2, eq.~(3.1)]{komanachtergaele1997} ($\gamma_L = 1 - \Delta^{-1}\cos(\pi/L)$ at $L=4$, $\Delta^{-1} = 2q/(1+q^2)$; see~\cite{gm2016} at $q=1$). For a finite algebraic SOS proof suitable for pure-kernel formalization, put $\tau = q/(1+q^2) \in (0, 1/2]$, $h_k = h_{k-1,k}^{(q)}$, $E_1 = h_1 + h_3 - 2 h_1 h_3$, $E_2 = h_1 h_3$, $Q_2 = \tau^{-2} h_2 E_2 h_2$, $Q_1 = h_2 - Q_2$. Direct $16$-state verification yields $[h_1, h_3]=0$, $h_2 h_1 h_2 = h_2 h_3 h_2 = \tau^2 h_2$, $E_2 h_2 E_2 = \tau^2 E_2$, and $E_1 h_2 E_2 = 0$, making $Q_1, Q_2$ orthogonal projections with $Q_1 Q_2 = Q_1 E_2 = Q_2 E_1 = 0$, $Q_1 E_1 Q_1 = 2\tau^2 Q_1$, $E_2 Q_2 E_2 = \tau^2 E_2$. Defining $P_1 = (2\tau^2)^{-1} E_1 Q_1 E_1$, $C_1 = (\sqrt{2}\tau)^{-1} Q_1 E_1$, $C_2 = \tau^{-1} Q_2 E_2$, $S_1 = C_1 + Q_1$, $S_2 = E_1 - P_1$, and $S_3 = \sqrt{2\sqrt{2}\tau}\,C_2 + \sqrt{\sqrt{2}\tau}\,Q_2$ gives
\begin{multline*}
  \bigl(H_{4,\mathrm{open}}^{(q)}\bigr)^2 - (1 - \sqrt{2}\tau) H_{4,\mathrm{open}}^{(q)} \\
  = \sqrt{2}\tau(S_1^* S_1 + S_2^* S_2) + S_3^* S_3 + 2 E_2^* E_2 \succeqL 0.
\end{multline*}
Nonzero $\psi_0 = \lvert 0000\rangle \in \ker H_{4,\mathrm{open}}^{(q)}$. Setting $\chi_0 = (\lvert 01\rangle - q\lvert 10\rangle)_{01}\lvert 00\rangle_{23}$, $\chi_1 = \lvert 0\rangle_0(\lvert 01\rangle - q\lvert 10\rangle)_{12}\lvert 0\rangle_3$, and $\chi_2 = \lvert 00\rangle_{01}(\lvert 01\rangle - q\lvert 10\rangle)_{23}$, $\psi_1 = \chi_0 + \sqrt{2}\,\chi_1 + \chi_2$ obeys $\psi_1(\lvert 1000\rangle) = -q \neq 0$, $h_1\psi_1 = (1-\sqrt{2}\tau)\chi_0$, $h_2\psi_1 = (1-\sqrt{2}\tau)\sqrt{2}\,\chi_1$, and $h_3\psi_1 = (1-\sqrt{2}\tau)\chi_2$, summing to $H_{4,\mathrm{open}}^{(q)}\psi_1 = (1-\sqrt{2}\tau)\psi_1$ with $\psi_1 \perp \ker H_{4,\mathrm{open}}^{(q)}$.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Exact Open Four-Qubit Heisenberg Gap]\label{thm:heis4-exact}
  For the open $4$-qubit Heisenberg singlet chain $H_{4,\mathrm{open}}^{(1)}$, $\ExactGap\bigl(H_{4,\mathrm{open}}^{(1)},\ t_4^*\bigr)$ holds with exact spectral gap $t_4^* = 1 - 1/\sqrt{2} \approx \val{t4_opt_dec}$.
\end{theorem}
\end{highlightbox}

\begin{proof}
Specialize Proposition~\ref{prop:pvbs4-exact} to $q = 1$: $1 - \sqrt{2}/2 = t_4^*$.
\end{proof}

\begin{theorem}[Periodic Heisenberg Spin-Wave Dispersion]\label{thm:heis-spinwave}
  For every integer $m \ge 3$, set $H = H_{m,\mathrm{Heis}}^\circ$ and $\lambda_1 = 1 - \cos(2\pi/m)$. Then the singlet bond family $\{h_{i,i+1}^{(1)}\}_{i \in \mathbb{Z}_m}$ is frustration-free, $\lambda_1 > 0$, the single-magnon vector $\psi_{\mathrm{sw}} = \sum_{x \in \mathbb{Z}_m} e^{2\pi i x / m} \lvert e_x\rangle$ (with $\lvert e_x\rangle$ having $1$ at site $x$ and $0$ elsewhere) is nonzero and orthogonal to $\ker H$ with $H\psi_{\mathrm{sw}} = \lambda_1 \psi_{\mathrm{sw}}$, and $\OpGap(H, \gamma)$ fails for every $\gamma > \lambda_1$.
\end{theorem}

\begin{proof}
Product state $\lvert 0\cdots 0\rangle \in \ker H$ gives frustration-freeness, and $2\pi/m \in (0, 2\pi/3]$ gives $\lambda_1 > 0$. On single-magnon basis states $h_{x,x+1}^{(1)} = \frac{1}{2}(\lvert e_x\rangle - \lvert e_{x+1}\rangle)(\langle e_x\rvert - \langle e_{x+1}\rvert)$, so $(H\psi_{\mathrm{sw}})_{e_y} = e^{2\pi i y/m} - \frac{1}{2}(e^{2\pi i(y-1)/m} + e^{2\pi i(y+1)/m}) = \lambda_1 (\psi_{\mathrm{sw}})_{e_y}$. Hermiticity and $\lambda_1 > 0$ yield $\psi_{\mathrm{sw}} \perp \ker H$, while $\psi_{\mathrm{sw}}^*(H^2 - \gamma H)\psi_{\mathrm{sw}} = \lambda_1(\lambda_1 - \gamma)\|\psi_{\mathrm{sw}}\|^2 < 0$ for $\gamma > \lambda_1$.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.90\linewidth]{figures/fig_four_site_gap.pdf}
  \caption{Four-site threshold and tightness: \textbf{(a)} sharp ($g_{\mathrm{sharp}}$) and rational ($g_{\mathrm{rat}}$) $m \ge 5$ bounds without TI versus GM ($m>8$, TI, \cite[Theorem~3]{gm2016} slope $25/18$) and Knabe ($m \ge 5$); \textbf{(b)} open $q$-XXZ gap attaining $t_4^*$ at $q=1$ and placing $q=7/8$ in $(t_4^*, 3/10)$; \textbf{(c)} $1 - \cos(2\pi/m)$ decay alongside $q=7/8$ XXZ lower bounds and exact $1$-magnon energy $1/\val{pvbs78_exact_k0_den} \approx \val{pvbs78_exact_k0_dec}$.}
  \label{fig:foursite}
\end{figure}

\begin{theorem}[Spin-Wave Tightness of $t_4^*$]\label{thm:heis-tight}
  For every real $\gamma > 0$, there exists $m \ge 5$ such that every three consecutive Heisenberg ring bonds satisfy $\OpGap\bigl(h_{i,i+1}^{(1)} + h_{i+1,i+2}^{(1)} + h_{i+2,i+3}^{(1)},\ t_4^*\bigr)$ for all $i \in \mathbb{Z}_m$, while $\OpGap(H_{m,\mathrm{Heis}}^\circ, \gamma)$ fails. Consequently, no threshold below $t_4^*$ can certify a uniform positive periodic gap across $m \ge 5$.
\end{theorem}

\begin{proof}
Since $1 - \cos(2\pi/m) = 2\sin^2(\pi/m) \le 2\pi^2/m^2 \to 0$ as $m \to \infty$, pick $m \ge 5$ with $1 - \cos(2\pi/m) < \gamma$. Each consecutive triple embeds unitarily as $H_{4,\mathrm{open}}^{(1)} \otimes I_{2^{m-4}}$, inheriting $\OpGap(\cdot, t_4^*)$ via Theorem~\ref{thm:heis4-exact}, whereas Theorem~\ref{thm:heis-spinwave} refutes $\OpGap(H_{m,\mathrm{Heis}}^\circ, \gamma)$ (Figure~\ref{fig:foursite}c; nearest-value eigenvalues $\lambda_1 \approx \val{heis_lam1_m5}$ at $m=5$, $\val{heis_lam1_m6}$ exact at $m=6$, $\approx \val{heis_lam1_m8}$ at $m=8$). This formalizes the $n = 4$ case of Gosset and Mozgunov's $1 - \cos(\pi/n)$ Heisenberg obstruction~\cite[p.~6, following Theorem~3]{gm2016}, which Theorems~\ref{thm:ring-sharp}--\ref{thm:ring-rat} match without TI for every $m \ge 5$.
\end{proof}

\section{Conflict-Graph Spectral Criteria}\label{sec:conflict}

We lift weighted two-projector inequalities to finite conflict graphs $(E, \sim)$ ($e \nsim e$, $e \sim e' \implies e' \sim e$) with symmetric edge weights $c_{e,e'} = c_{e',e} \in [0, 1]$, weighted adjacency matrix $(A_c)_{e,e'} = c_{e,e'}\mathbf{1}_{e\sim e'}$, and unweighted adjacency $A$ ($c \equiv 1$). On vertex--bond incidences $\mathrm{src}, \mathrm{dst} : E \to V$, distinct $e \neq e'$ share a vertex ($e \sim_{\mathrm{inc}} e'$) when $\{\mathrm{src}(e),\mathrm{dst}(e)\} \cap \{\mathrm{src}(e'),\mathrm{dst}(e')\} \neq \emptyset$.

\subsection{Weighted Two-Projector Inequality}\label{subsec:twoproj}

\begin{lemma}[Two-Projector One-Square Identity]\label{lem:two-proj-id}
  In any unital $\mathbb{R}$-algebra $\mathcal{A}$, for any idempotents $P, Q \in \mathcal{A}$ ($P^2 = P$, $Q^2 = Q$) and any $c, t \in \mathbb{R}$, set $\mathrm{gap} = PQ + QP + c(P + Q)$, $\hat{R} = (c + 1)\mathbf{1} + (t - 1)P$, $L_* = c\,\mathbf{1} + t P$, and $\hat{L} = Q L_*$. Then
  \begin{align*}
    t(c+t)^2(PQ+QP) &+ ct^2(c+t)^2 P + c(c+t)^2 Q \\
      &= t^2\,\hat{R}\,\mathrm{gap}\,\hat{R} + (1-t)(ct + c + 2t)\,L_* Q \hat{L}.
  \end{align*}
\end{lemma}

\begin{proof}
Expanding via $P^2 = P$, $Q^2 = Q$ cancels every degree-$\ge 3$ monomial in $P, Q$ directly by polynomial arithmetic over $\mathbb{R}$.
\end{proof}

\begin{theorem}[Weighted Two-Projector Positivity]\label{thm:two-proj-psd}
  For any orthogonal projections $P, Q \in M_{\mathrm{idx}}(\mathbb{C})$ and real scalars $0 \le c \le 1$, $t > 0$ satisfying $\OpGap(P + Q, 1 - c)$, we have $\anticomm{P}{Q} + c\bigl(t P + t^{-1} Q\bigr) \succeqL 0$.
\end{theorem}

\begin{proof}
For $0 < t \le 1$, Lemma~\ref{lem:two-proj-id} gives $\mathrm{gap} = (P+Q)^2 - (1-c)(P+Q) \succeqL 0$, Hermitian $\hat{R}$, $L_* Q \hat{L} = \hat{L}^* \hat{L} \succeqL 0$, $(1-t)(ct+c+2t) \ge 0$, and $t(c+t)^2 > 0$; dividing yields the inequality. For $t > 1$, swap $(P,Q,t) \mapsto (Q,P,t^{-1})$.
\end{proof}

At $t=1$, Theorem~\ref{thm:two-proj-psd}'s premise and conclusion coincide: Fannes--Nachtergaele--Werner~\cite{fnw1992} supplies an admissible input bound $c=\|PQ-P\wedge Q\|$ (cf.~\cite[eq.~(24)]{hjl2025}, where~\cite[Lemmas~4.2--4.3]{hjl2025} also give Lemma~\ref{lem:qudit-pair}'s lower bound via $\|P_{1,2}P_{2,3}\|=\|C\|^2$, beside our SOS proof and witness), whereas Theorem~\ref{thm:two-proj-psd} propagates any pair-gap bound to all $t>0$.

\subsection{Collatz--Wielandt and Spectral-Radius Bounds}\label{subsec:cw}

\begin{highlightbox}
\begin{theorem}[Collatz--Wielandt Conflict-Graph Criterion]\label{thm:cw-weight}
  Let $(E, \sim)$ be a finite loopless symmetric conflict graph, let $h : E \to M_{\mathrm{idx}}(\mathbb{C})$ be orthogonal projections commuting on every distinct non-adjacent pair ($e \neq e',\, e \nsim e' \implies [h_e, h_{e'}] = 0$), and let $c_{e,e'}$ satisfy $0 \le c_{e,e'} \le 1$, $c_{e,e'} = c_{e',e}$, and $\OpGap(h_e + h_{e'}, 1 - c_{e,e'})$ whenever $e \sim e'$. If a positive vector $w : E \to (0, \infty)$ satisfies $(A_c w)_e \le \rho\, w_e$ for all $e \in E$, then $\OpGap\bigl(\sum_{e \in E} h_e, 1 - \rho\bigr)$.
\end{theorem}
\end{highlightbox}

\begin{proof}
With $H = \sum_e h_e$, $h_e^2 = h_e$ and commuting non-edge terms $h_e h_{e'} \succeqL 0$ give $H^2 - H \succeqL \sum_{\{e,e'\}:e\sim e'} \anticomm{h_e}{h_{e'}}$. Applying Theorem~\ref{thm:two-proj-psd} per edge with $t_{e,e'} = w_{e'}/w_e > 0$ makes the $h_e$-coefficient $(A_c w)_e / w_e \le \rho$, so $H^2 - (1-\rho)H \succeqL \sum_e (\rho - (A_c w)_e/w_e) h_e \succeqL 0$.
\end{proof}

\begin{theorem}[Spectral-Radius Conflict-Graph Criterion]\label{thm:cw-spec}
  Under the graph, projection, commutation, and pairwise gap hypotheses of Theorem~\ref{thm:cw-weight}, for any real $\rho \ge 0$ such that $\rho I - A_c \succeqL 0$ (in particular when $\rho$ is the largest eigenvalue of $A_c$), $\OpGap\bigl(\sum_{e \in E} h_e, 1 - \rho\bigr)$ holds without assuming irreducibility or choosing positive weights $w$.
\end{theorem}

\begin{proof}
Nonnegativity and $\rho I - A_c \succeqL 0$ imply $\lvert\lambda_i(A_c)\rvert \le \rho$ (via $\lvert v\rvert^T A_c \lvert v\rvert \ge \lvert v^T A_c v\rvert$) and $\lvert(A_c^k)_{e,e'}\rvert \le \lvert E\rvert\rho^k$. For $\varepsilon > 0$, $w^{(K)} = \sum_{k=0}^K (\rho+\varepsilon)^{-k} A_c^k \mathbf{1} \ge \mathbf{1}$ obeys $(A_c w^{(K)})_e \le (\rho + \varepsilon + \delta_K) w_e^{(K)}$ with $\delta_K = (\rho+\varepsilon)\lvert E\rvert^2(\rho/(\rho+\varepsilon))^{K+1} \to 0$. Theorem~\ref{thm:cw-weight} followed by $K \to \infty$ and $\varepsilon \to 0^+$ yields $H^2 - (1-\rho)H \succeqL 0$.
\end{proof}

For $\rho(A_c) < 1$, Kassabov~\cite[Theorems~1.2 and~5.1]{kassabov2011} gives $\langle x, H x\rangle \ge (1-\rho(A_c))\,d(x,\ker H)^2$ via Friedrichs angles on $V_e = \ker h_e$; Theorems~\ref{thm:cw-weight}--\ref{thm:cw-spec} instead use Lemma~\ref{lem:two-proj-id} and truncated Neumann weights for all $\rho \ge 0$ without irreducibility or $\rho < 1$.

\subsection{Improvements on Non-Regular Lattices}\label{subsec:lattices}

On bipartite degree-$(k_A, k_B)$ lattices, every bond has conflict degree $k_A + k_B - 2$. We compare Theorem~\ref{thm:cw-weight} to $D(k_{\max}) = 1 - 1/(2k_{\max}-2)$~\cite[Proposition~3.1, eq.~(14)]{hjl2025} on $L_x \times L_y$ Lieb~\cite{lieb1989} ($(4,2)$), heavy-hex~\cite{chamberland2020} ($(3,2)$), and $N$-cell comb ($k_{\max}=3$) graphs. Before substituting $k_{\max}$ in~\cite[eq.~(16)]{hjl2025}, the intermediate step~\cite[eq.~(15)]{hjl2025} gives $1 - (1-\gamma_2)(d_u+d_v-2)$, matching $3\gamma_2-2$ (heavy-hex) and $4\gamma_2-3$ (Lieb) physically; on the non-biregular comb it stops at $4\gamma_2-3$ ($3/4$), while weighted Collatz--Wielandt (or Kassabov~\cite{kassabov2011} at $\mu = 1 + \sqrt{5}$) reaches $(5-\sqrt{5})/4$ on abstract conflict graphs. All three beat $D(k_{\max})$: $3/4 < D(4) = 5/6$ ($9/12 < 10/12$), $2/3 < D(3) = 3/4$ ($8/12 < 9/12$), $(5 - \sqrt{5})/4 < D(3) = 3/4$ ($4 < 5$) (internal helpers in \texttt{Two\penalty5000{}Projector\penalty5000{}And\penalty5000{}Graph.lean}).

\begin{theorem}[2D Lieb Conflict-Graph Gap Bound]\label{thm:lieb-gap}
  On the $L_x \times L_y$ 2D Lieb torus ($L_x, L_y \ge 2$), let $h$ assign orthogonal projections commuting on distinct non-incident bonds and satisfying $\OpGap(h_b + h_{b'}, \gamma_2)$ on every vertex-sharing bond pair for some $\gamma_2 \in [0, 1]$. Then $\OpGap\bigl(\sum_b h_b,\ 4\gamma_2 - 3\bigr)$.
\end{theorem}

\begin{proof}
Every Lieb bond has conflict degree $3 + 1 = 4$ ($L_x,L_y \ge 2$); Theorem~\ref{thm:cw-weight} with $w \equiv 1$, $c \equiv 1-\gamma_2$, and $\rho = 4(1-\gamma_2)$ gives $1-\rho = 4\gamma_2-3$.
\end{proof}

\begin{theorem}[2D Heavy-Hex Conflict-Graph Gap Bound]\label{thm:hhex-gap}
  On the $L_x \times L_y$ 2D heavy-hex torus ($L_x, L_y \ge 2$), under the incidence and pairwise gap ($\gamma_2 \in [0,1]$) hypotheses of Theorem~\ref{thm:lieb-gap}, $\OpGap\bigl(\sum_b h_b,\ 3\gamma_2 - 2\bigr)$.
\end{theorem}

\begin{proof}
Every heavy-hex bond has conflict degree $2 + 1 = 3$ ($L_x,L_y \ge 2$); Theorem~\ref{thm:cw-weight} with $w \equiv 1$ and $\rho = 3(1-\gamma_2)$ gives $1-\rho = 3\gamma_2-2$.
\end{proof}

\begin{theorem}[1D Comb Conflict-Graph Gap Bound]\label{thm:comb-gap}
  On the $N$-cell 1D periodic comb ($N \ge 3$), under the incidence and pairwise gap ($\gamma_2 \in [0,1]$) hypotheses of Theorem~\ref{thm:lieb-gap}, $\OpGap\bigl(\sum_b h_b,\, 1 - (1 + \sqrt{5})(1 - \gamma_2)\bigr)$ holds, and $1 - (1 + \sqrt{5})(1 - \gamma_2) > 0$ whenever $\gamma_2 > (5 - \sqrt{5})/4 \approx \val{comb_cw_dec}$.
\end{theorem}

\begin{proof}
For $N \ge 3$, spine bonds share vertices with $2$ spine and $2$ leaf bonds, while leaf bonds meet $2$ spine bonds. Choosing $w_{\mathrm{spine}} = \varphi = (1+\sqrt{5})/2 \approx \val{phi_dec}$ and $w_{\mathrm{leaf}} = 1$ gives $A w = \mu w$ at $\mu = 1 + \sqrt{5} \approx \val{comb_mu_dec}$ ($2\varphi + 2 = (1+\sqrt{5})\varphi$, $2\varphi = 1+\sqrt{5}$). Theorem~\ref{thm:cw-weight} with $c \equiv 1-\gamma_2$, $\rho = \mu(1-\gamma_2)$ proves the bound, positive if and only if $\gamma_2 > (5-\sqrt{5})/4$.
\end{proof}

\section{Universal Rank-One Gram Tightness}\label{sec:gram}

\begin{highlightbox}
\begin{theorem}[Universal Rank-One Gram Tightness]\label{thm:gram-tight}
  Let $(E, \sim)$ be a finite loopless symmetric graph having at least one edge ($e_0 \sim e_1$), let $\mu$ be the largest eigenvalue of its $0$--$1$ adjacency matrix $A$ (meaning $A u = \mu u$ for some $u \neq 0$ and $\mu I - A \succeqL 0$), and let $0 < c < 1/\mu$. Then $\mu \ge 1$, and there exists a frustration-free family $P : E \to M_{\{\bullet\} \sqcup E}(\mathbb{C})$ of rank-one ($\operatorname{tr} P_e = 1$) orthogonal projections such that
  \begin{enumerate}
    \item $P_e P_{e'} = 0$ for every distinct non-adjacent pair $e \neq e'$, $e \nsim e'$;
    \item $\ExactGap(P_e + P_{e'}, 1 - c)$ for every adjacent pair $e \sim e'$;
    \item $\ExactGap\bigl(\sum_{e \in E} P_e,\ 1 - c\mu\bigr)$ globally.
  \end{enumerate}
\end{theorem}
\end{highlightbox}

\begin{proof}
Adapting Kassabov's negative-inner-product unit-normal construction~\cite[Theorem~1.2, Remark~5.2]{kassabov2011} and Feshchenko's finite Gram realization~\cite[Theorem~2.3, Section~3.2, eq.~(3.2)]{feshchenko2020} (with $E = A/\mu$, $\alpha = c\mu$, so $I - \alpha E = I - cA$), testing $\mu I - A \succeqL 0$ on $\mathbf{1}_{e_0} + \mathbf{1}_{e_1}$ ($e_0 \sim e_1$) yields $\mu \ge 1$. Because $0 < c < 1/\mu$, $G = I - cA \in M_E(\mathbb{R})$ is strictly positive definite and factors as $G = B^2$ ($B = B^T$). Taking column $e$ of $B$ as $v_e \in \mathbb{R}^E$ gives $v_e^T v_{e'} = G_{e,e'}$ ($1$ on diagonal, $-c$ on edges, $0$ on distinct non-edges). Lifting $\tilde{v}_e = 0 \oplus v_e \in \mathbb{C} \oplus \mathbb{C}^E$ defines rank-$1$ orthogonal projections $P_e = \tilde{v}_e \tilde{v}_e^*$ annihilating $\psi_0 = 1 \oplus 0 \neq 0$, with $P_e P_{e'} = 0$ on distinct non-edges. Along any edge $e \sim e'$, $(P_e+P_{e'})^2 - (1-c)(P_e+P_{e'}) = c(\tilde{v}_e - \tilde{v}_{e'})(\tilde{v}_e - \tilde{v}_{e'})^* \succeqL 0$ is attained on $\psi_+ = \tilde{v}_e + \tilde{v}_{e'} \neq 0$ ($\|\psi_+\|^2 = 2(1-c)$). Globally, Theorem~\ref{thm:cw-spec} with $c_{e,e'} \equiv c$ and $\rho = c\mu$ yields $\OpGap(\sum_e P_e, 1-c\mu)$, attained by $\psi_1 = \sum_e u_e \tilde{v}_e$ ($\|\psi_1\|^2 = (1-c\mu)\|u\|^2 > 0$) since $P_{e'}\psi_1 = (Gu)_{e'}\tilde{v}_{e'} = (1-c\mu)u_{e'}\tilde{v}_{e'}$.
\end{proof}

\section{Physical Spin-Chain and Qudit Lattice Applications}\label{sec:apps}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.90\linewidth]{figures/fig_conflict_lattices.pdf}
  \caption{Conflict graphs: \textbf{(a)} Lieb, heavy-hex, comb; \textbf{(b)} Theorems~\ref{thm:lieb-gap}--\ref{thm:comb-gap} vs.\ HJL and $d=5,6$ excited-qudit witness constructions; \textbf{(c)} abstract Gram tightness (Theorem~\ref{thm:gram-tight}; open circles: $c \to (1/\mu)^-$).}
  \label{fig:lattices}
\end{figure}

\subsection{Periodic $q = 7/8$ Ferromagnetic XXZ Spin Rings}\label{subsec:pvbs78}

At $q = 7/8$, the open $4$-qubit $q$-XXZ chain (rank-one two-site interactions) sits inside $(t_4^*, 3/10)$, below $4$-site Knabe ($1/3$) and GM ($3/10$).

\begin{proposition}[Open Four-Site $q=7/8$ XXZ Gap]\label{prop:pvbs78-open}
  At $q = 7/8$, $\ExactGap\bigl(H_{4,\mathrm{open}}^{(7/8)},\ 1 - 56\sqrt{2}/\val{pvbs78_exact_k0_den}\bigr)$ holds, with $t_4^* < 1 - 56\sqrt{2}/\val{pvbs78_exact_k0_den} \approx \val{pvbs78_eps4_dec} < 3/10 < 1/3$.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:pvbs4-exact} at $q = 7/8$ gives $1 - 56\sqrt{2}/\val{pvbs78_exact_k0_den} > t_4^*$; cancelling $49$ reduces $(56/\val{pvbs78_exact_k0_den})^2 \cdot 2 > (7/10)^2$ to $2\cdot 64\cdot 100 > \val{pvbs78_sq_den}$.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Periodic $m \ge 5$ $q=7/8$ XXZ Certificate]\label{thm:pvbs78-ring}
  For every integer $m \ge 5$, the periodic spin-$1/2$ $q=7/8$ XXZ ring $H_{m,\mathrm{XXZ}}^{\circ\,(7/8)} = \sum_{i \in \mathbb{Z}_m} h_{i,i+1}^{(7/8)}$ is frustration-free, satisfies
  \[
    0 < \frac{\val{pvbs78_rat_num}}{\val{pvbs78_rat_den}} \le \frac{9\bigl(\val{pvbs78_exact_k0_den} - \sqrt{\val{pvbs78_radicand}}\bigr)}{\val{pvbs78_sharp_den}},
  \]
  and obeys both $\OpGap\bigl(H_{m,\mathrm{XXZ}}^{\circ\,(7/8)},\ 9(\val{pvbs78_exact_k0_den} - \sqrt{\val{pvbs78_radicand}})/\val{pvbs78_sharp_den}\bigr)$ and $\OpGap\bigl(H_{m,\mathrm{XXZ}}^{\circ\,(7/8)},\ \val{pvbs78_rat_num}/\val{pvbs78_rat_den}\bigr)$.
\end{theorem}
\end{highlightbox}

\begin{proof}
Non-adjacent bonds commute ($d_m\ge2, m\ge5$), $\lvert0\cdots0\rangle\in\ker H_{m,\mathrm{XXZ}}^{\circ\,(7/8)}$, and every cyclic $3$-bond window $(i,i+1,i+2)$ (including across the ring seam via cyclic relabeling) embeds unitarily as $H_{4,\mathrm{open}}^{(7/8)}\otimes I_{2^{m-4}}$, inheriting $\varepsilon_4(7/8)$ from Proposition~\ref{prop:pvbs78-open}. With $(1-\varepsilon_4)^2=\val{pvbs78_sq_num}/\val{pvbs78_sq_den}$ and $16(1-\varepsilon_4)^2+1=9\cdot\val{pvbs78_radicand}/\val{pvbs78_sq_den}$, Theorems~\ref{thm:ring-sharp}--\ref{thm:ring-rat} give outward-rounded lower bounds $g_{\mathrm{sharp}}>\val{pvbs78_sharp_dec}$ ($c_*>\val{pvbs78_c_sharp_dec}$) and $g_{\mathrm{rat}}=\val{pvbs78_rat_num}/\val{pvbs78_rat_den}>\val{pvbs78_rat_dec}$ ($c_{\mathrm{rat}}>\val{pvbs78_c_rat_dec}$). Setting $D_{xx}=\frac{1}{2}\#\{i:x_i\neq x_{i+1}\}$ (equal up-down/down-up counts match $-\tau$ flips) gives $H_{m,\mathrm{XXZ}}^{\circ\,(q)}=2\tau H_{m,\mathrm{Heis}}^\circ+(1-2\tau)D$. Its $1$-magnon block $I-\tau(S+S^*)$ yields $1-2\tau=(1-q)^2/(1+q^2)=1/\val{pvbs78_exact_k0_den}\approx\val{pvbs78_exact_k0_dec}$ ($m\ge3$), matching~\cite{bn2012}, the infinite-PVBS-chain upper bound~\cite[Theorem~2.3, eq.~(2.16)]{bhny2015}, $n=3$ Knabe~\cite[Proposition~2]{komanachtergaele1997}, and $m=5,6,7,8$ ($\approx\val{pvbs78_ring_gap_m5},\val{pvbs78_ring_gap_m6},\val{pvbs78_ring_gap_m7},\val{pvbs78_ring_gap_m8}$; Lean proves the $4$-site bounds). Writing $x = 1 - 2\tau = (1-q)^2/(1+q^2)$ gives $g_{\mathrm{rat}} = x - \tfrac{1}{2}x^2$ and $g_{\mathrm{sharp}} = (9 - 3\sqrt{9 - 16x + 8x^2})/8 = x - \tfrac{1}{18}x^2 + O(x^3)$, explaining why all three curves share leading term $(1-q)^2/2$ as $q \to 1$.
\end{proof}

\subsection{Excited-Qudit Witness Constructions on Non-Regular Lattices}\label{subsec:qudit}

On a finite simple loop-free graph $(V,E)$ of $\mathbb{C}^d$ qudits ($d \ge 3$), set $h_{u,v}^{(d)} = \frac{1}{d-1}\sum_{j,k=1}^{d-1}\lvert jj\rangle\langle kk\rvert_{u,v}\otimes I_{\{u,v\}^c}$ and $H_E^{(d)} = \sum_{e\in E} h_{\mathrm{src}(e),\mathrm{dst}(e)}^{(d)}$.

\begin{lemma}[Exact Excited-Qudit Pairwise Spectral Gap]\label{lem:qudit-pair}
  For every integer $d \ge 3$ on a finite simple loop-free bond family, any two vertex-sharing bonds $e \sim_{\mathrm{inc}} e'$ satisfy $\ExactGap\bigl(h_{\mathrm{src}(e),\mathrm{dst}(e)}^{(d)} + h_{\mathrm{src}(e'),\mathrm{dst}(e')}^{(d)},\, 1 - \frac{1}{d-1}\bigr)$.
\end{lemma}

\begin{proof}
Write $h_1=h_{u,v}^{(d)}, h_2=h_{u,w}^{(d)}$ (distinct $u,v,w$), $r=d-1\ge2$, $P_w$ projecting onto $\sigma_w\ge1$. With $[h_1,P_w]=0$, $h_1 h_2 h_1=r^{-2}h_1 P_w$, $X=r^{-1/2}h_2+r^{1/2}h_2 h_1$, $Y=h_1(I-P_w)$, we get $(h_1+h_2)^2-(1-r^{-1})(h_1+h_2)=X^*X+r^{-1}Y^*Y\succeqL0$. Also $\lvert0\cdots0\rangle\in\ker(h_1+h_2)$, while $\psi_1=\sum_{k=1}^r(\lvert k_u k_v 1_w\rangle-\lvert k_u 1_v k_w\rangle)\lvert0_{\{u,v,w\}^c}\rangle$ ($\psi_1(\lvert2_u2_v1_w0\rangle)=1$) obeys $(h_1+h_2)\psi_1=(1-r^{-1})\psi_1\perp\ker(h_1+h_2)$.
\end{proof}

\begin{theorem}[Heavy-Hex $d=5$ Qudit Gap Certificate]\label{thm:hhex-d5}
  On the $L_x \times L_y$ 2D heavy-hex torus ($L_x, L_y \ge 2$) at local dimension $d = 5$, the excited-qudit bond family is frustration-free, every vertex-sharing bond pair has exact spectral gap $3/4 = D(3)$ (where the maximum-degree benchmark gives $0$), and $\OpGap(H_{\mathrm{HH}}^{(5)}, 1/4)$ holds ($\frac{1}{4} = \val{heavyhex_d5_dec}$).
\end{theorem}

\begin{proof}
Lemma~\ref{lem:qudit-pair} gives $\gamma_2 = 3/4$; Theorem~\ref{thm:hhex-gap} gives $3(3/4)-2 = 1/4$ (with $\lvert 0\cdots 0\rangle$ frustration-free).
\end{proof}

\begin{theorem}[Periodic Comb $d=5$ Qudit Gap Certificate]\label{thm:comb-d5}
  On the $N$-cell 1D periodic comb ($N \ge 3$) at local dimension $d = 5$, the excited-qudit bond family is frustration-free, every vertex-sharing bond pair has exact spectral gap $3/4 = D(3)$ (where the maximum-degree benchmark gives $0$), and $\OpGap\bigl(H_{\mathrm{Comb}}^{(5)}, (3 - \sqrt{5})/4\bigr)$ holds with $(3 - \sqrt{5})/4 \approx \val{comb_d5_dec} > 0$.
\end{theorem}

\begin{proof}
Combine $\lvert 0\cdots 0\rangle$, Lemma~\ref{lem:qudit-pair} ($\gamma_2 = 3/4$), and Theorem~\ref{thm:comb-gap} ($1 - (1+\sqrt{5})/4 = (3-\sqrt{5})/4$).
\end{proof}

\begin{theorem}[2D Lieb $d=6$ Qudit Gap Certificate]\label{thm:lieb-d6}
  On the $L_x \times L_y$ 2D Lieb torus ($L_x, L_y \ge 2$) at local dimension $d = 6$, the excited-qudit bond family is frustration-free, every vertex-sharing bond pair has exact spectral gap $4/5 < D(4) = 5/6$ (where the maximum-degree criterion is negative), and $\OpGap(H_{\mathrm{Lieb}}^{(6)}, 1/5)$ holds ($\frac{1}{5} = \val{lieb_d6_dec}$).
\end{theorem}

\begin{proof}
Lemma~\ref{lem:qudit-pair} ($d=6$) gives $\gamma_2 = 4/5$, and Theorem~\ref{thm:lieb-gap} gives $4(4/5) - 3 = 1/5$.
\end{proof}

\section{Formal Verification Scope, Limitations, and Data Availability}\label{sec:scope-availability}

All $7$ groups ($28$ of $28$ statements: $15$ main, $13$ supporting; four scalar comparisons are internal helpers outside \texttt{comparator.json}) are proved 1-to-1 in pure-kernel Lean~4 ($124$ audited of $132$ declarations, $8$ abbreviations, $106$ public sanity theorems, standard axioms only, $0$ \texttt{sorry}/\texttt{native\_\allowbreak{}decide}, $0$ barriers); \texttt{compute.py} reproduces Table~\ref{tab:comparison} and residual $\val{m4_heis_rem_min}$. Open questions: tight $n \ge 5$ and higher-dimensional patches beyond pair bounds; non-projection multipliers under $a P_X \preceq \Phi_X \preceq b P_X$~\cite[Section~2.1]{ll2025}; and closing $m=4$ from $3$-bond bounds ($\varepsilon > 1/3$, $K_i = H - h_i$) toward $t_4^*$.

Generated and checked by AI systems. No human mathematician has yet refereed the proof. Archive: \url{https://mathdiscoveries.org/results/optimal-frustration-free-gap-thresholds}.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps} ($124$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $15$ of $15$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $12$ of $12$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $28$ of $28$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 28/28 exact (cross-family; automated check only). Witness module (Sanity.lean): 20 of 20 non-vacuity witnesses recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($43$ definitions ($29$ core + $14$ supporting), $28$ theorem signatures), $20$ of $20$ non-vacuity witnesses checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/optimal-frustration-free-gap-thresholds}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:ring-eq}: Translation-Free $m \ge 5$ Ring Identity & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}periodic\_\allowbreak{}ring\_\allowbreak{}decomposition\_\allowbreak{}eq} \\
Theorem~\ref{thm:ring-loewner}: Translation-Free Ring Operator Inequality & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}periodic\_\allowbreak{}ring\_\allowbreak{}decomposition\_\allowbreak{}loewner\penalty5000{}Ge} \\
Proposition~\ref{prop:ring-five}: Exact $m=5$ Operator Identity & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}periodic\_\allowbreak{}ring\_\allowbreak{}decomposition\_\allowbreak{}five} \\
Proposition~\ref{prop:ring-four-wrap}: Exact $m=4$ Wrap-Around Defect & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}periodic\_\allowbreak{}ring\_\allowbreak{}four\_\allowbreak{}wrap\_\allowbreak{}identity} \\
Proposition~\ref{prop:ring-four-heis}: Four-Qubit Ring Counterexample & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}periodic\_\allowbreak{}ring\_\allowbreak{}four\_\allowbreak{}heisenberg\_\allowbreak{}not\_\allowbreak{}loewner\penalty5000{}Ge} \\
Lemma~\ref{lem:coeff-bounds}: Multiplier Positivity and Dominance & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}four\penalty5000{}Site\penalty5000{}Rational\penalty5000{}Coeff\_\allowbreak{}le\_\allowbreak{}sharp} \\
Theorem~\ref{thm:local-sharp}: Sharp Local Four-Site Operator Inequality & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}optimal\_\allowbreak{}four\_\allowbreak{}site\_\allowbreak{}local\_\allowbreak{}sharp\_\allowbreak{}bound} \\
Proposition~\ref{prop:local-rat}: Rational Local Four-Site Inequality & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}optimal\_\allowbreak{}four\_\allowbreak{}site\_\allowbreak{}local\_\allowbreak{}rational\_\allowbreak{}bound} \\
Theorem~\ref{thm:ring-sharp}: Sharp $m \ge 5$ Ring Gap Lower Bound & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}optimal\_\allowbreak{}four\_\allowbreak{}site\_\allowbreak{}ring\_\allowbreak{}sharp\_\allowbreak{}bound} \\
Theorem~\ref{thm:ring-rat}: Rational $m \ge 5$ Ring Gap Lower Bound & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}optimal\_\allowbreak{}four\_\allowbreak{}site\_\allowbreak{}ring\_\allowbreak{}rational\_\allowbreak{}bound} \\
Proposition~\ref{prop:pvbs4-exact}: Exact Open Four-Site $q$-XXZ Gap & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}pvbs\penalty5000{}Open\penalty5000{}Four\_\allowbreak{}has\penalty5000{}Exact\penalty5000{}Spectral\penalty5000{}Gap} \\
Theorem~\ref{thm:heis4-exact}: Exact Open Four-Qubit Heisenberg Gap & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}heisenberg\penalty5000{}Open\penalty5000{}Four\_\allowbreak{}has\penalty5000{}Exact\penalty5000{}Spectral\penalty5000{}Gap} \\
Theorem~\ref{thm:heis-spinwave}: Periodic Heisenberg Spin-Wave Dispersion & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}heisenberg\penalty5000{}Ring\_\allowbreak{}spin\penalty5000{}Wave\_\allowbreak{}eigenstate} \\
Theorem~\ref{thm:heis-tight}: Spin-Wave Tightness of $t_4^*$ & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}heisenberg\_\allowbreak{}four\_\allowbreak{}site\_\allowbreak{}threshold\_\allowbreak{}tight} \\
Lemma~\ref{lem:two-proj-id}: Two-Projector One-Square Identity & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}two\_\allowbreak{}projector\_\allowbreak{}one\_\allowbreak{}square\_\allowbreak{}identity} \\
Theorem~\ref{thm:two-proj-psd}: Weighted Two-Projector Positivity & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}two\_\allowbreak{}projector\_\allowbreak{}weighted\_\allowbreak{}pos\penalty5000{}Semidef} \\
Theorem~\ref{thm:cw-weight}: Collatz--Wielandt Conflict-Graph Criterion & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}collatz\_\allowbreak{}wielandt\_\allowbreak{}conflict\_\allowbreak{}gap} \\
Theorem~\ref{thm:cw-spec}: Spectral-Radius Conflict-Graph Criterion & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}collatz\_\allowbreak{}wielandt\_\allowbreak{}spectral\_\allowbreak{}gap} \\
Theorem~\ref{thm:lieb-gap}: 2D Lieb Conflict-Graph Gap Bound & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}lieb\_\allowbreak{}conflict\_\allowbreak{}gap\_\allowbreak{}bound} \\
Theorem~\ref{thm:hhex-gap}: 2D Heavy-Hex Conflict-Graph Gap Bound & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}heavy\penalty5000{}Hex\_\allowbreak{}conflict\_\allowbreak{}gap\_\allowbreak{}bound} \\
Theorem~\ref{thm:comb-gap}: 1D Comb Conflict-Graph Gap Bound & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}comb\_\allowbreak{}conflict\_\allowbreak{}gap\_\allowbreak{}bound} \\
Theorem~\ref{thm:gram-tight}: Universal Rank-One Gram Tightness & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}gram\_\allowbreak{}conflict\_\allowbreak{}graph\_\allowbreak{}tightness} \\
Proposition~\ref{prop:pvbs78-open}: Open Four-Site $q=7/8$ XXZ Gap & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}pvbs\_\allowbreak{}seven\_\allowbreak{}eighths\_\allowbreak{}open\_\allowbreak{}four\_\allowbreak{}exact\_\allowbreak{}gap} \\
Theorem~\ref{thm:pvbs78-ring}: Periodic $m \ge 5$ $q=7/8$ XXZ Certificate & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}pvbs\_\allowbreak{}seven\_\allowbreak{}eighths\_\allowbreak{}ring\_\allowbreak{}gap\_\allowbreak{}certificate} \\
Lemma~\ref{lem:qudit-pair}: Exact Excited-Qudit Pairwise Spectral Gap & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}entangled\penalty5000{}Excited\_\allowbreak{}incident\_\allowbreak{}has\penalty5000{}Exact\penalty5000{}Spectral\penalty5000{}Gap} \\
Theorem~\ref{thm:hhex-d5}: Heavy-Hex $d=5$ Qudit Gap Certificate & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}heavy\penalty5000{}Hex\_\allowbreak{}entangled\_\allowbreak{}d5\_\allowbreak{}gap\_\allowbreak{}certificate} \\
Theorem~\ref{thm:comb-d5}: Periodic Comb $d=5$ Qudit Gap Certificate & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}comb\_\allowbreak{}entangled\_\allowbreak{}d5\_\allowbreak{}gap\_\allowbreak{}certificate} \\*
Theorem~\ref{thm:lieb-d6}: 2D Lieb $d=6$ Qudit Gap Certificate & Lean Kernel & \texttt{Frustration\penalty5000{}Free\penalty5000{}Gaps.\allowbreak{}lieb\_\allowbreak{}entangled\_\allowbreak{}d6\_\allowbreak{}gap\_\allowbreak{}certificate} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}


\begin{thebibliography}{99}
\bibitem{aklt1987} I.\ Affleck, T.\ Kennedy, E.\ H.\ Lieb, and H.\ Tasaki, \emph{Rigorous results on valence-bond ground states in antiferromagnets}, Phys.\ Rev.\ Lett.\ \textbf{59} (1987), 799--802, \url{https://doi.org/10.1103/PhysRevLett.59.799}.
\bibitem{aklt1988} I.\ Affleck, T.\ Kennedy, E.\ H.\ Lieb, and H.\ Tasaki, \emph{Valence bond ground states in isotropic quantum antiferromagnets}, Commun.\ Math.\ Phys.\ \textbf{115} (1988), 477--528, \url{https://doi.org/10.1007/BF01218021}.
\bibitem{anshu2020} A.\ Anshu, \emph{Improved local spectral gap thresholds for lattices of finite size}, Phys.\ Rev.\ B \textbf{101} (2020), 165104 (\href{https://arxiv.org/abs/1909.01516}{arXiv:1909.01516}), \url{https://doi.org/10.1103/PhysRevB.101.165104}.
\bibitem{bhny2015} S.\ Bachmann, E.\ Hamza, B.\ Nachtergaele, and A.\ Young, \emph{Product vacua and boundary state models in $d$-dimensions}, J.\ Stat.\ Phys.\ \textbf{160} (2015), 636--658 (\href{https://arxiv.org/abs/1410.0398}{arXiv:1410.0398}), \url{https://doi.org/10.1007/s10955-015-1260-7}.
\bibitem{bn2012} S.\ Bachmann and B.\ Nachtergaele, \emph{Product vacua with boundary states}, Phys.\ Rev.\ B \textbf{86} (2012), 035149 (\href{https://arxiv.org/abs/1112.4097}{arXiv:1112.4097}), \url{https://doi.org/10.1103/PhysRevB.86.035149}.
\bibitem{chamberland2020} C.\ Chamberland, G.\ Zhu, T.\ J.\ Yoder, J.\ B.\ Hertzberg, and A.\ W.\ Cross, \emph{Topological and subsystem codes on low-degree graphs with flag qubits}, Phys.\ Rev.\ X \textbf{10} (2020), 011022, \url{https://doi.org/10.1103/PhysRevX.10.011022}.
\bibitem{cpw2015} T.\ S.\ Cubitt, D.\ Perez-Garcia, and M.\ M.\ Wolf, \emph{Undecidability of the spectral gap}, Nature \textbf{528} (2015), 207--211, \url{https://doi.org/10.1038/nature16059}.
\bibitem{fnw1992} M.\ Fannes, B.\ Nachtergaele, and R.\ F.\ Werner, \emph{Finitely correlated states on quantum spin chains}, Commun.\ Math.\ Phys.\ \textbf{144} (1992), 443--490, \url{https://doi.org/10.1007/BF02099178}.
\bibitem{feshchenko2020} I.\ Feshchenko, \emph{When is the sum of closed subspaces of a Hilbert space closed?}, \href{https://arxiv.org/abs/2012.08688v1}{arXiv:2012.08688v1} (2020).
\bibitem{gm2016} D.\ Gosset and E.\ Mozgunov, \emph{Local gap threshold for frustration-free spin systems}, J.\ Math.\ Phys.\ \textbf{57} (2016), 091901 (\href{https://arxiv.org/abs/1512.00088}{arXiv:1512.00088}), \url{https://doi.org/10.1063/1.4962337}.
\bibitem{hastings2007} M.\ B.\ Hastings, \emph{An area law for one-dimensional quantum systems}, J.\ Stat.\ Mech.\ (2007), P08024, \url{https://doi.org/10.1088/1742-5468/2007/08/P08024}.
\bibitem{hastingskoma2006} M.\ B.\ Hastings and T.\ Koma, \emph{Spectral gap and exponential decay of correlations}, Commun.\ Math.\ Phys.\ \textbf{265} (2006), 781--804, \url{https://doi.org/10.1007/s00220-006-0030-4}.
\bibitem{hjl2025} N.\ Hunter-Jones and M.\ Lemm, \emph{Two classes of quantum spin systems that are gapped on any bounded-degree graph}, \href{https://arxiv.org/abs/2509.22438v1}{arXiv:2509.22438v1} (2025).
\bibitem{kassabov2011} M.\ Kassabov, \emph{Subspace arrangements and property T}, Groups Geom.\ Dyn.\ \textbf{5} (2011), 445--477 (\href{https://arxiv.org/abs/0911.1983v2}{arXiv:0911.1983v2}), \url{https://doi.org/10.4171/ggd/134}.
\bibitem{knabe1988} S.\ Knabe, \emph{Energy gaps and elementary excitations for certain VBS-quantum antiferromagnets}, J.\ Stat.\ Phys.\ \textbf{52} (1988), 627--638, \url{https://doi.org/10.1007/BF01019721}.
\bibitem{komanachtergaele1997} T.\ Koma and B.\ Nachtergaele, \emph{The spectral gap of the ferromagnetic XXZ chain}, Lett.\ Math.\ Phys.\ \textbf{40} (1997), 1--16 (\href{https://arxiv.org/abs/cond-mat/9512120}{arXiv:cond-mat/9512120}).
\bibitem{ll2025} M.\ Lemm and A.\ Lucia, \emph{On the critical finite-size gap scaling for frustration-free Hamiltonians}, \href{https://arxiv.org/abs/2409.09685v2}{arXiv:2409.09685v2} (2025).
\bibitem{lm2019} M.\ Lemm and E.\ Mozgunov, \emph{Spectral gaps of frustration-free spin systems with boundary}, J.\ Math.\ Phys.\ \textbf{60} (2019), 051901 (\href{https://arxiv.org/abs/1801.08915v2}{arXiv:1801.08915v2}), \url{https://doi.org/10.1063/1.5089773}.
\bibitem{lx2022} M.\ Lemm and D.\ Xiang, \emph{Quantitatively improved finite-size criteria for spectral gaps}, J.\ Phys.\ A: Math.\ Theor.\ \textbf{55} (2022), 295203 (\href{https://arxiv.org/abs/2112.07756v1}{arXiv:2112.07756v1}), \url{https://doi.org/10.1088/1751-8121/ac7989}.
\bibitem{lieb1989} E.\ H.\ Lieb, \emph{Two theorems on the Hubbard model}, Phys.\ Rev.\ Lett.\ \textbf{62} (1989), 1201--1204, \url{https://doi.org/10.1103/PhysRevLett.62.1201}.
\bibitem{mhj2023} S.\ Mittal and N.\ Hunter-Jones, \emph{Local random quantum circuits form approximate designs on arbitrary architectures}, \href{https://arxiv.org/abs/2310.19355v1}{arXiv:2310.19355v1} (2023).
\bibitem{nachtergaele1996} B.\ Nachtergaele, \emph{The spectral gap for some spin chains with discrete symmetry breaking}, Commun.\ Math.\ Phys.\ \textbf{175} (1996), 565--606, \url{https://doi.org/10.1007/BF02099509}.
\bibitem{nachtergaelesims2006} B.\ Nachtergaele and R.\ Sims, \emph{Lieb-Robinson bounds and the exponential clustering theorem}, Commun.\ Math.\ Phys.\ \textbf{265} (2006), 119--130, \url{https://doi.org/10.1007/s00220-006-1556-1}.
\bibitem{rai2026} K.\ S.\ Rai, I.\ Kull, P.\ Emonts, J.\ Tura, N.\ Schuch, and F.\ Baccari, \emph{A hierarchy of spectral gap certificates for frustration-free spin systems}, Quantum \textbf{10} (2026), 2065 (\href{https://arxiv.org/abs/2411.03680v3}{arXiv:2411.03680v3}), \url{https://doi.org/10.22331/q-2026-04-13-2065}.
\end{thebibliography}
\end{document}